\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\title{A volume-uniform quantum noise-estimation law on periodic gradient-code states}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the joint copy-number and lattice-size minimax precision for a calibrated phase-dephasing family of $\mathbb Z_N$ gradient-code states on a periodic square lattice. For every fixed $N\ge2$, side length $L\ge5$, and $n\ge1$ independent copies, the worst-case mean absolute noise-parameter error is of order $(nL^2)^{-1/8}$ even with arbitrary collective quantum measurements. A simultaneous product measurement of edge shift observables gives exactly independent degree-four vertex-star outcomes on a positive-density independent set. For the converse, the common Fourier eigenbasis gives an exact chi-square partition sum; modular plaquette closure and finite connected-edge enumeration bound its logarithm by a constant times $L^2t^8$ near maximal dephasing, uniformly in volume. The result concerns calibrated noise estimation in this known state family, not state-agnostic detection of a mixed-state symmetry-breaking phase.
\end{abstract}

\section{Model and question}
Mixed-state order and the operational cost of observing it are distinct questions. For example, fidelity and higher-R\'enyi correlators have been investigated in the context of strong-to-weak symmetry breaking \cite{Lessa25}, while state-agnostic observation can be computationally hard \cite{Feng25}. We study a different, calibrated estimation problem: the state preparation geometry and noise family are known, but the noise strength is unknown. How does the sharp precision depend jointly on the number of copies and the number of sites?

Fix an integer $N\ge2$. Let $G_L$ be the graph of the periodic square lattice $(\mathbb Z/L\mathbb Z)^2$ with $L\ge5$, with $V=L^2$ vertices and $2V$ edges, oriented along the positive coordinate directions. On each edge place an $N$-level system with basis $|j\rangle$, $j\in A=\mathbb Z_N$, and operators
\[
 Z|j\rangle=\omega^j|j\rangle,\qquad X|j\rangle=|j+1\rangle,\qquad
 \omega=e^{2\pi i/N}.
\]
For a vertex labeling $g\in A^V$, write $(dg)_e=g_{\mathrm{head}(e)}-g_{\mathrm{tail}(e)}$. Its gradient image $C=\operatorname{im}d\subset A^{2V}$ is a finite abelian group of size $|C|=N^{V-1}$: the kernel is exactly the constant labelings because the graph is connected. Define
\[
 |C\rangle=|C|^{-1/2}\sum_{c\in C}|c\rangle .
\]
Apply independently to every edge the same random-$Z$ channel $\mathcal E_p$ with probability $1-p$ for the identity and $p/(N-1)$ for each of the other $N-1$ powers of $Z$. Let $p_{\max}=(N-1)/N$, restrict $p\in[0,p_{\max}]$, and set $t=1-p/p_{\max}\in[0,1]$. On an edge the channel preserves every diagonal matrix unit and multiplies every off-diagonal matrix unit by $t$: for a nonzero difference of labels the character sum over nonzero residues equals $-1$, also for composite $N$. Hence the dephased physical state on the full edge Hilbert space has support in the code and satisfies
\begin{equation}
 \rho_L(t)=\frac{1}{|C|}\sum_{a,b\in C}
     t^{|a-b|}|a\rangle\langle b|,                             \label{eq:state}
\end{equation}
where $|c|$ is the number of nonzero edge entries and $0^0=1$. This formula is exact including both endpoints.

The resource is $n\ge1$ independently prepared full states of size $L$, with ideal measurements allowed jointly on all their edge systems. Only the scalar $p$ is unknown. Define the minimax mean absolute error
\[
 \mathcal R_{n,L}=\inf_{\text{measurements and estimators}}\;
       \sup_{p\in[0,p_{\max}]}\E_p|\widehat p-p|.
\]
This counts complete copies, not preparation time or individual local measurement cost.
\begin{theorem}[Uniform volume-copy minimax law]\label{thm:main}
For each fixed integer $N\ge2$ there exist $0<c_N\le C_N<\infty$ independent of $n\ge1$ and $L\ge5$ such that
\begin{equation}
 c_N(nL^2)^{-1/8}\le\mathcal R_{n,L}\le C_N(nL^2)^{-1/8}.       \label{eq:main}
\end{equation}
The corresponding fixed-confidence minimax radius (for example, 95 percent success) has the same order. The upper bound is attained by simultaneous product edge $X$-basis measurements, while the lower permits arbitrary joint positive operator-valued measurements (POVMs) and randomized or adaptive processing.
\end{theorem}
The volume uniformity is important. A fixed-graph likelihood bound proportional to the total dimension of the code yields constants that can grow exponentially with the lattice size, and does not prove \eqref{eq:main}.

\section{Parallel product readout: exact independence}
For a gradient $c\in C$ let $X_c=\bigotimes_e X_e^{c_e}$. Translation by $c$ preserves the code, and substituting \eqref{eq:state} gives the exact expectation
\begin{equation}
 \tr(\rho_L(t)X_c)=t^{|c|}.                                    \label{eq:shift}
\end{equation}
Choose an independent set of vertices $I$ in $G_L$ by the greedy selection that deletes each selected vertex and its neighbors. At most five are deleted per selection, so $M=|I|\ge V/5$. For $i\in I$ introduce $h_i=d1_i$, the gradient of the indicator of vertex $i$. Each $h_i$ has four nonzero edge entries $\pm1$; the supports of these stars are disjoint. For every tuple of residues $m_i\in A$,
\begin{equation}
 \left|\sum_{i\in I}m_i h_i\right|=4\,\#\{i:m_i\ne0\}.          \label{eq:support}
\end{equation}
This identity holds also for composite $N$, since a nonzero residue multiplied by $\pm1$ remains nonzero.

Measure each edge in the spectral basis of $X$, recording the eigenvalue $\omega^{J_e}$. On a given copy form
$Y_i=\sum_e (h_i)_e J_e\pmod N$. The edge shift operators commute, so the joint character moments of the observed variables are, using \eqref{eq:shift} and \eqref{eq:support},
\begin{align}
 \E_t\!\left[\omega^{\sum_{i\in I}m_iY_i}\right]
 &=\tr\!\left(\rho_L(t)\prod_{i\in I}X_{h_i}^{m_i}\right)
 =t^{4\,\#\{i:m_i\ne0\}} \notag\\
 &=\prod_{i\in I}\gamma_t(m_i),\qquad
 \gamma_t(0)=1,\quad\gamma_t(m\ne0)=t^4.                       \label{eq:chars}
\end{align}
Uniqueness of the finite group Fourier transform proves exact mutual independence; no assumption of independence of general edge outcomes is made. The common marginal is
\[
 \mathbb P_t(Y_i=0)=\frac{1+(N-1)t^4}{N},\qquad
 \mathbb P_t(Y_i=a\ne0)=\frac{1-t^4}{N}.
\]
Thus a single simultaneous edge measurement extracts $M$ mutually independent star variables, including at the degenerate endpoints. The $n$ copies supply $K=nM$ independent observations of $A_i=\cos(2\pi Y_i/N)$, bounded by one in absolute value with mean $t^4$.

Let $\bar A$ be their empirical mean. Its expected absolute error for $t^4$ is at most $K^{-1/2}$ by the variance bound. Clip $\bar A$ to $[0,1]$ and take
\[
 \widehat p=p_{\max}\bigl(1-\operatorname{clip}_{[0,1]}(\bar A)^{1/4}\bigr).
\]
Clipping does not increase error relative to $t^4$, and $|s^{1/4}-r^{1/4}|\le|s-r|^{1/4}$ for nonnegative $s,r$ by subadditivity of the fourth-root function. Jensen's inequality gives
\begin{equation}
 \E_t|\widehat p-p|\le p_{\max} K^{-1/8}
       \le p_{\max}5^{1/8}(nV)^{-1/8}.                         \label{eq:upper}
\end{equation}
For confidence $1-\alpha$, Hoeffding's inequality for the bounded independent variables gives radius at most $p_{\max}[2\log(2/\alpha)/K]^{1/8}$, capped at $p_{\max}$. This proves the upper bound uniformly over the full prior. Independence here has been established from the actual joint quantum moments, rather than inferred from a count of formal observables.

\section{Full-state indistinguishability}
We now use the exact quantum likelihood, so the argument applies without a restriction on the measurement. On the code subspace the matrices \eqref{eq:state} are convolution matrices of the finite abelian group $C$. They commute, and their common orthonormal character eigenbasis has eigenvalues
\[
 q_t(\chi)=|C|^{-1}\sum_{c\in C}t^{|c|}\overline{\chi(c)},
       \qquad \chi\in\widehat C.
\]
They are probabilities by positivity of $\rho_L(t)$; $q_0$ is the uniform law on $\widehat C$. Parseval for characters gives the exact chi-square identity
\begin{equation}
 1+\chi^2(q_t\Vert q_0)
       =\sum_{c\in C}t^{2|c|}=:Z_L(t).                         \label{eq:chi}
\end{equation}
In detail, the likelihood ratio minus one is
$\sum_{c\ne0}t^{|c|}\overline{\chi(c)}$; the uniform average of its squared modulus is the sum of the squared coefficients. The ratio is real by the positive eigenvalue representation. For $n$ copies,
\begin{equation}
 1+\chi^2(q_t^{\otimes n}\Vert q_0^{\otimes n})=Z_L(t)^n .      \label{eq:tensor}
\end{equation}
The trace distance between the quantum tensor states equals the total variation distance between these classical laws, since the states share an eigenbasis and a support. Consequently every measurement is limited by their distinguishability. The main step is to obtain a bound on $Z_L(t)$ with constants that do not depend on volume.

\begin{lemma}[Uniform low-coherence partition bound]\label{lem:poly}
For each $N\ge2$, constants $a_N,A_N,t_N>0$ exist such that for $L\ge5$ and $0\le t\le t_N$,
\[
 \exp(a_N V t^8)\le Z_L(t)\le \exp(A_N Vt^8).
\]
\end{lemma}
\begin{proof}
Identify every nonzero edge of a gradient $c=dg$ with the dual edge that crosses it. A dual vertex is a primal plaquette. Its oriented sum of the four gradient residues vanishes by telescoping, even across the periodic seams. Thus a dual vertex cannot have exactly one incident nonzero edge: that sole nonzero residue could not sum to zero in $\mathbb Z_N$. Every vertex of a connected nonempty support component has degree at least two within that component. A finite graph of minimum degree at least two contains a cycle (consider a maximal simple path and a second neighbor of its terminal vertex). The dual square torus for $L\ge5$ is simple and has girth four, so every such connected component has at least four edges. This includes noncontractible components and branched supports; no simple-loop representation is assumed.

For a given support of $k$ edges, there are at most $(N-1)^k$ gradient vectors with that support, upon forgetting all integrability constraints and assigning arbitrary nonzero residues to its edges. Let $\mathcal P$ denote all nonempty connected dual edge sets with at least four edges, and put $w(S)=[(N-1)t^2]^{|S|}$ on $\mathcal P$. A support decomposes uniquely into distinct connected components, each in $\mathcal P$. We can upper-bound the sum by including all subsets of $\mathcal P$ without enforcing that components be disjoint and non-touching. Since every term is nonnegative,
\begin{equation}
 Z_L(t)\le\prod_{S\in\mathcal P}(1+w(S))
         \le\exp\left(\sum_{S\in\mathcal P}w(S)\right).        \label{eq:poly}
\end{equation}
This is a finite overcount, not an infinite-volume expansion requiring convergence of connected correlations.

For each $k$, the number of connected $k$-edge sets in a degree-four graph with $V$ vertices is at most $V4^{2k}$. To see this, double all edges of a given set. The resulting connected even-degree multigraph admits an Euler circuit of length $2k$ (start a closed trail and splice in additional closed trails until every doubled edge is used). Choose a deterministic starting vertex and circuit, for instance the lexicographically first representation with fixed vertex and direction labels. The starting vertex and ordered $2k$ steps determine exactly the underlying edge set, so this map injects the connected sets into walks of length $2k$; there are at most $V4^{2k}$ walks. It allows all torus wraparounds.

If $16(N-1)t^2\le1/2$, we have
\begin{align}
 \sum_{S\in\mathcal P}w(S)
 &\le V\sum_{k\ge4}[16(N-1)t^2]^k \notag\\
 &\le 2[16(N-1)]^4 Vt^8.                                     \label{eq:sum}
\end{align}
Equations \eqref{eq:poly}--\eqref{eq:sum} yield the upper bound, with $A_N=2[16(N-1)]^4$.

For the matching order of $\log Z_L(t)$, consider just the gradients $\sum_{i\in I}m_i h_i$ from the disjoint stars used above. They are all distinct since their edge supports are disjoint and each star has $\pm1$ entries. By \eqref{eq:support} their total contribution to $Z_L(t)$ equals
\[
 (1+(N-1)t^8)^M .
\]
As $M\ge V/5$, its logarithm is bounded below by $a_N Vt^8$ on the same fixed small-$t$ interval (reducing $t_N$ if necessary). This establishes the lower bound of the lemma and identifies the correct power of coherence in the full likelihood.
\end{proof}

\section{Sharp lower bound}
Choose a positive constant $\eta_N$ sufficiently small that
$16(N-1)\eta_N^2\le1/2$ and $A_N\eta_N^8\le\log 2$, with $\eta_N\le1$. Test the two legal noise values
\[
 t_0=0,\qquad t_1=\eta_N(nV)^{-1/8}.
\]
They lie in the small-$t$ regime of Lemma~\ref{lem:poly}. Equations \eqref{eq:tensor} and \eqref{eq:sum} give
\[
 \chi^2(q_{t_1}^{\otimes n}\Vert q_0^{\otimes n})
 \le \exp(A_N nV t_1^8)-1\le1.
\]
Hence $\TV(q_{t_1}^{\otimes n},q_0^{\otimes n})\le1/2$ by Cauchy--Schwarz. The total variation distance of the observation law for any measurement, including arbitrary collective measurements and randomized processing, is at most this same bound by trace-distance contraction. The two noise parameters differ by
$\Delta p=p_{\max}\eta_N(nV)^{-1/8}$. For any estimator with output distributions $\mu_0,\mu_1$, the common subprobability measure has mass $1-\TV(\mu_0,\mu_1)\ge1/2$. Integrating the triangle inequality
$|\widehat p-p_0|+|\widehat p-p_1|\ge\Delta p$ against it gives
\[
 \max_{j=0,1}\E_j|\widehat p-p_j|\ge \Delta p/4 .
\]
This proves the lower bound in \eqref{eq:main}. A success radius smaller than $\Delta p/2$ at both points would yield a binary test (using the two disjoint error balls); its average error cannot be less than $(1-\TV)/2\ge1/4$. Thus a 95 percent confidence minimax radius has the same lower order. Together with the constructive upper bound, this proves Theorem~\ref{thm:main} for every $n\ge1,L\ge5$, and fixed $N\ge2$.

\section{Discussion}
The loss of precision near complete dephasing comes from the four-edge star: the first nontrivial calibrated shift signal is of order $t^4$, and the full-state distinguishability cost is of order $nL^2t^8$. The collective quantum lower bound confirms that the local signal's fourth-root inversion is not merely an artifact of a chosen measurement. Conversely, the exact joint character factorization explains why many star measurements on one copy genuinely improve the precision. The bound is uniform in both resources, not just an asymptotic in copies at fixed lattice size.

This is not a universal statement about mixed-state order or fidelity correlators \cite{Lessa25}, nor does it contradict the state-agnostic hardness results of \cite{Feng25}. The graph, preparation, iid phase channel and one-dimensional parameter family in this paper are fully known. We do not infer the efficiency of estimating a normalized nonlinear observable for an arbitrary unknown state, and do not claim the same exponent for open boundaries, correlated noise, or imperfect measurements. The result counts $n$ complete edge states; if individual measurements are charged, the corresponding total edge-readout budget must be distinguished. It supplies one exact model of the relation between observation resources and identifiable precision.

\paragraph{AI assistance.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X. The arguments and conditions needed for the claims are included in the text.


\begin{thebibliography}{9}
\bibitem{Lessa25}
L.~A.~Lessa, R.~Ma, J.-H.~Zhang, Z.~Bi, M.~Cheng and C.~Wang,
\emph{Strong-to-Weak Spontaneous Symmetry Breaking in Mixed Quantum States},
PRX Quantum \textbf{6}, 010344 (2025),
\href{https://arxiv.org/abs/2405.03639}{arXiv:2405.03639}.
\bibitem{Feng25}
X.~Feng, Z.~Cheng and M.~Ippoliti,
\emph{Hardness of observing strong-to-weak symmetry breaking},
Phys. Rev. Lett. \textbf{135}, 200402 (2025),
\href{https://arxiv.org/abs/2504.12233}{arXiv:2504.12233}.
\end{thebibliography}
\end{document}